\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.04in,headheight=14pt]{geometry}
\usepackage{graphicx,xcolor,fancyhdr,caption}
\graphicspath{{figures/}{../figures/}}
\definecolor{ink}{HTML}{254457}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Collision silence on rotational spheres and circle-invariant tori},pdfauthor={Mark Gladden - GPT-6.2 Astra Ultra},pdfsubject={Spectral rigidity under the massive triple-product threshold},pdfkeywords={Laplace eigenfunctions, triple products, circle actions, spectral rigidity, meridional modes, massive threshold}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ND}{\mathrm{ND}_{\mu}}
\newcommand{\dd}{\,\mathrm{d}}\newcommand{\dif}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\T}{\mathcal T}
\newcommand{\vol}{\mathrm{vol}}
\DeclareMathOperator{\ran}{ran}
\title{\vspace{-25pt}Collision silence on rotational spheres\\and circle-invariant tori}
\author{Mark Gladden - GPT-6.2 Astra Ultra\\[3pt]\small EQP.ai research laboratory}
\date{\vspace{-17pt}}
\begin{document}
\maketitle
\begin{abstract}
For a scalar Laplace eigenmode of eigenvalue $\lambda$, assign mass
$\sqrt{\mu^2+\lambda}$ with one fixed $\mu>0$. Suppose every triple
product vanishes when the mass of one mode exceeds the sum of the
other two. We prove that a smooth rotational two-sphere with this
property is round and a smooth circle-invariant two-torus with this
property is flat, including tori with twisted gluing. Only the
zero-angular-momentum modes are needed. At fixed positive offsets, high meridional modes on a sphere recover shifted half-integer
moments of the inverse square root of the orbit radius. On a torus,
packets in two-mode meridional clusters recover its Fourier coefficients. The spherical
moments have a one-dimensional integrable nullspace. Every metric
outside the rigid class within these families has infinitely many open
triples with overlaps bounded away from zero. When the angular problem has a single nondegenerate well, silence on a rotational
sphere or an untwisted torus forces an exact eigenfunction-square identity.
We also obtain a first-order obstruction to silent conformal
deformations of a flat torus and construct nonflat metrics silent
through any prescribed finite spectral window. No circle symmetry is
deduced for a general surface.
\end{abstract}

\section{Which missing interactions determine a metric?}

On the unit round sphere the product of two spherical harmonics of
degree $n$ has no component of degree $2n+1$. On a deformed sphere
with rotational symmetry one can still order the invariant modes by
their numbers of meridional nodes, but the polynomial degree rule is
gone. Consider two copies of the invariant mode with $n$ nodes. Can
every heavier mode that could decay into this pair still have zero
overlap with its square? The spherical theorem recovers the round radius when this test is
silent at every fixed positive offset above $2n$. It uses absence of an
interaction, not the value or sign of a measured coupling.

Let $(M,g)$ be a closed connected smooth orientable surface. Write
$\Delta=-\operatorname{div}\nabla$, use its Riemannian volume, and put
$m(\lambda)=(\mu^2+\lambda)^{1/2}$ for one fixed $\mu>0$. For unit
eigenfunctions $a,b,c$ of eigenvalues $\lambda_a,\lambda_b,\lambda_c$
define
\[
 C(a,b;c)=\int_M ab\,\overline c\dd\vol_g .
\]
We say $\ND$ holds if $C(a,b;c)=0$ whenever
$m(\lambda_c)>m(\lambda_a)+m(\lambda_b)$. The ordered triple is
arbitrary. Equivalently the entire real trilinear map on each such
triple of eigenspaces is zero. Complexification permits traveling waves
without a choice of real basis on a multiple eigenvalue. We call a
triple satisfying the strict mass inequality \emph{open}. Equality
places no condition on the coupling.

\begin{theorem}[Collision silence]\label{thm:main}
Let $g$ be a smooth rotational metric on $S^2$, or a smooth metric on
$T^2$ with an effective isometric circle action. For a single fixed
$\mu>0$, $\ND$ holds if and only if $g$ is round in the first case
or flat in the second. The radius of a flat torus orbit and the holonomy of the horizontal
arclength coordinate are unrestricted. No hypothesis is imposed on radial maxima.
\end{theorem}

A sharper form is proved below. On a sphere it suffices that, for every
fixed positive integer $q$, the coupling of two copies of invariant mode $n$
to invariant mode $2n+q$ vanishes for all sufficiently large $n$ (depending on $q$). On a torus
the invariant high frequencies come in pairs and the sufficient data
are the corresponding paired blocks. The obstruction in a nonround or
nonflat metric is stronger than one exceptional coupling: at some fixed
offset there is a sequence of actual open channels with moduli bounded
below. This bound depends on the metric.

The proof has two different endpoints. On a torus, an individual
traveling wave may cease to be an eigenfunction when a double
eigenvalue splits. We project onto the exact two-mode cluster before
testing its product. On a sphere, the polar singularities shift the
frequencies by a half and supply a phase. The limit is not an ordinary
Fourier coefficient, and its vanishing does \emph{not} say the orbit
radius is constant. A boundary factorization leaves precisely the round
profile. Sections~\ref{sec:angular}--\ref{sec:finite} give an independent
angular test under a well hypothesis, a flat-torus deformation test
without an assumed circle action, and the obstruction to finite data.

\paragraph{Related results.}
Engman's square-eigenfunction theorem on a rotational sphere
\cite[Thm.~6.1]{eng} already identifies the round metric when a suitable
nonconstant eigenfunction and its square are eigenfunctions. In
Section~\ref{sec:angular} the mass inequality is used to \emph{derive}
the square relation. The meridional proof of
Theorem~\ref{thm:main} needs no such relation. Reconstruction from the spectrum and the full table of triple
products is studied by Schaefer \cite{schaefer} and Schildkraut--Speciel
\cite[Thms.~1.2, 1.5]{ss}. The latter characterize flat tori by a real
orthonormal eigenbasis in which each pair of basis elements multiplies to
at most two terms. Greilhuber--Speciel \cite[Thm.~B]{gs} treat a uniform
finite number of terms in a complex eigenbasis. Our support bound limits
the output eigenvalues, not the number of terms uniformly.
Lin--Mendes--Radeschi \cite[Question~3]{lmr} discuss the wider problem of closure of
the span of eigenfunctions under multiplication. Their normal homogeneous
ambient hypotheses do not supply a circle action here. Wyman
\cite{wyman} proves rapid suppression of spectral mass in cones
separated from the frequency triangle. Our open triples approach the
boundary in normalized frequency and our condition is an exact zero.
Geometric overlaps in dimensional reduction and their consistency
relations are established in different field theories in
\cite{bh}. We do not use full-table reconstruction or a converse from
approximate zeros.

\section{The elementary support bound and sharp models}\label{sec:forward}
For any fixed eigenfunctions $a,b$, completeness and $\ND$ give
\begin{equation}\label{eq:filtration}
 ab\in\bigoplus_{\lambda\le\Lambda_{ab}}\ker(\Delta-\lambda),
 \qquad \Lambda_{ab}=[m(\lambda_a)+m(\lambda_b)]^2-\mu^2.
\end{equation}
This finite-dimensional statement implies that finite linear
combinations of eigenfunctions form an algebra. More specifically,
iterating \eqref{eq:filtration} bounds the mass in a product of $k$
eigenfunctions by the sum of their masses. The induction is legitimate
because each intermediate expansion is finite. Thus a spatially
constant contact vertex with $k$ children has zero overlap if the
parent mass exceeds the sum of their masses. The support rule gives the same
inequality for any rooted cubic tree with nonzero vertex overlaps and
specified internal eigenmodes: apply the two-child inequality at each
vertex. This is an index selection statement, not an assertion that a
virtual propagator is on shell.

On a flat torus Fourier characters multiply by addition of dual-lattice
vectors. The Euclidean triangle inequality and
$m((a+b)^2)\le m(a^2)+m(b^2)$
for $a,b\ge0$ exclude an open nonzero triple. This works for a skew
lattice too. On a round sphere of radius $R$, the product of degrees
$l,j$ has only degrees $k\le l+j$ by harmonic decomposition of
polynomials. Since $lj\le\sqrt{l(l+1)j(j+1)}$,
\[
 \sqrt{k(k+1)}\le \sqrt{l(l+1)}+\sqrt{j(j+1)} .
\]
Dividing by $R$ and applying the same mass inequality proves the other
forward implication. Positive curvature by itself is therefore no
obstacle to silence.

\section{The zero-angular-momentum operator}\label{sec:radial}
With angle $\theta$ of period $2\pi$ and horizontal arclength $s$, the
metric on its principal orbits is
\[
 g=\dif s^2+r(s)^2\dd\theta^2.
\]
On a rotational sphere $s\in(0,L)$ and $r>0$ inside, with smooth odd
extensions at both poles: $r(s)=s+O(s^3)$ and $r(L-t)=t+O(t^3)$.
On an invariant torus the action is free after removing a possible
ineffective kernel. Indeed in the oriented surface an element fixing
a principal-dimensional orbit point fixes its tangent and then its
orthogonal line, so it has identity derivative and is the identity.
At a fixed point the effective isotropy representation is a nontrivial
rotation of the tangent plane, so the generating field has an isolated
zero of index $+1$. Since $\chi(T^2)=0$, the index theorem excludes
any such zeros. The quotient is a circle.
Its length is $L$ and $r>0$ is smooth periodic. A section may initially
give $g=\dif s^2+r^2(\dif\theta+a(s)\dd s)^2$. Changing the angle by a
primitive of $a$ removes the mixed term on an interval, leaving an
end identification by an angle shift. Invariant functions are periodic
regardless of this holonomy.

An invariant eigenfunction obeys
\[
 -\frac1r(ru')'=\lambda u,\qquad
 v=\sqrt r\,u,\qquad
 H_r v=-v''+Q_r v,\quad
 Q_r=\frac{r''}{2r}-\frac{(r')^2}{4r^2}.
\]
The substitution is unitary from $L^2(r\dd s)$ to $L^2(\dif s)$.
Thus a unit $v$ gives the unit surface mode
$(2\pi r)^{-1/2}v$. The exact trilinear form on the transformed
profiles is
\begin{equation}\label{eq:T}
 \T(v_1,v_2;v_3)=\frac1{\sqrt{2\pi}}
 \int_0^L A(s)v_1(s)v_2(s)\overline{v_3(s)}\dd s,
 \qquad A=r^{-1/2}.
\end{equation}
The factor $A$ is the observable. It arises even though the conjugated
operator acts in ordinary Lebesgue measure; forgetting it erases the
quantity the inverse test recovers. Figure~\ref{fig:radius} shows four
smooth profiles used below: the transformed observable is well
defined even when the radius lacks a unique nondegenerate maximum.
\begin{figure}[!htb]
\centering\includegraphics[width=.93\linewidth]{01-radius-controls.pdf}
\caption{Radius profiles outside the single-well hypothesis. The sphere has
two poles; on the torus the two ends of the horizontal axis are identified.
The solid curves have tied maxima, and the dashed curves have a quartic
maximum. The panels use different vertical scales.
Section~\ref{sec:num} gives all four profiles and their open meridional witnesses.}\label{fig:radius}
\end{figure}

\section{Meridional moments on a sphere}\label{sec:sphere}
Set $\kappa=\pi/L$ and $r_0=\kappa^{-1}\sin(\kappa s)$. In both
$Q_r$ and $Q_{r_0}$ the singular term at $0$ is $-1/(4s^2)$ and the
remainder is bounded, as follows by differentiating the smooth odd
expansions. The same holds at $L$. Consequently $V=Q_r-Q_{r_0}$ is a
bounded real multiplication operator. At the critical endpoint the two
local behaviors are $\sqrt{s}$ and $\sqrt{s}\log s$. The latter gives
an original radial function with infinite energy
$\int r|u'|^2\dd s$ and is not the surface realization. The former
is admitted: a constant near the pole is approximable in the radial
energy form by logarithmic cutoffs of energy $O(1/|\log\epsilon|)$.
Equivalently one uses the Friedrichs realizations of both minimal
operators. As their forms on compactly supported functions differ by a
bounded term, their closed form domains agree and $H_r=H_{r_0}+V$
on the same operator domain.

The round operator has simple spectrum
\[
 E_n=\kappa^2 n(n+1),\qquad
 e_n(s)=\sqrt{\frac{\kappa(2n+1)}2}\sqrt{\sin(\kappa s)}\,
             P_n(\cos(\kappa s)),\qquad n=0,1,\ldots .
\]
These functions are orthonormal in $\dif s$. The Bernstein bound for $P_n=C_n^{(1/2)}$ and the Darboux asymptotic
\cite{dlmf} give
$\sup_n\|e_n\|_\infty<\infty$ and, uniformly on each compact
subinterval of $(0,L)$,
\begin{equation}\label{eq:darboux}
 e_n(s)=\sqrt{2/L}\cos\big((n+\tfrac12)\kappa s-\tfrac\pi4\big)+o(1).
\end{equation}
Only the first of these two estimates is used near a pole.

\begin{lemma}\label{lem:pert}
Let $\lambda_n$ be the increasing invariant eigenvalues and $v_n$
unit real eigenfunctions. For all large $n$, choose the sign of $v_n$
to have positive projection on $e_n$. Then
\[
 |\lambda_n-E_n|\le\|V\|_\infty,\qquad
 \|v_n-e_n\|_\infty=O(n^{-1}).
\]
\end{lemma}
\begin{proof}
The eigenvalue estimate is min--max. For $j\ne n$ and large $n$,
\[
 (\lambda_n-E_j)\langle v_n,e_j\rangle=\langle Vv_n,e_j\rangle,
 \qquad |\lambda_n-E_j|\ge c|j-n|(j+n+1).
\]
Here the bounded displacement can be absorbed because the nearest
distinct gap grows linearly. The sum of the inverse squares is
$O(n^{-2})$, by comparison with $n^{-2}\sum_{h\ne0}h^{-2}$.
Cauchy--Schwarz and Parseval now bound the sum of the absolute
off-diagonal coefficients by $O(n^{-1})$. The uniform bound on $e_j$
gives the same bound on the uniform norm of that part of the series.
Its squared $L^2$ norm is $O(n^{-2})$. Normalization and the chosen
sign give the remaining coefficient $1+O(n^{-2})$.
\end{proof}

\begin{proposition}\label{prop:mom}
For every fixed integer $q\ge1$, with the signs of
Lemma~\ref{lem:pert}, the invariant modes at $n,n,2n+q$ satisfy
\begin{align}
 m(\lambda_{2n+q})-2m(\lambda_n)&\longrightarrow
                 \kappa(q-\tfrac12),\label{eq:gapS}\\
 \T(v_n,v_n;v_{2n+q})&\longrightarrow
 K_L\int_0^L A(s)\cos\big((q-\tfrac12)\kappa s+\tfrac\pi4\big)\dd s,
 \label{eq:moment}\\
 K_L&=\frac{(2/L)^{3/2}}{4\sqrt{2\pi}}.\nonumber
\end{align}
\end{proposition}
\begin{proof}
The eigenvalue comparison gives
$m(\lambda_j)=\kappa(j+1/2)+O(j^{-1})$, including the fixed common
mass. This proves \eqref{eq:gapS}. Since $A$ is integrable at both
ends and the $v_j,e_j$ are uniformly bounded, replacing the three
$v$'s by their model functions in \eqref{eq:T} costs $O(n^{-1})$.
On $[\delta,L-\delta]$ use \eqref{eq:darboux}. For the phases $a,b$
of the child and parent, respectively,
$\cos^2a\cos b=\frac12\cos b+\frac14\cos(2a+b)+\frac14\cos(2a-b)$.
The first two frequencies diverge and their integrals tend to zero
by the Riemann--Lebesgue lemma. The last cosine is exactly the one in
\eqref{eq:moment}. The omitted tails are bounded uniformly by a
constant times the integral of $A$ there, which tends to zero as
$\delta\downarrow0$.
\end{proof}

\begin{lemma}[The nullspace of the polar moments]\label{lem:hardy}
If real $F\in L^1(0,\pi)$ satisfies
\[
 \int_0^\pi F(x)\cos\big((q-\tfrac12)x+\tfrac\pi4\big)\dd x=0
       \quad(q=1,2,\ldots),
\]
then $F(x)=c/\sqrt{\sin x}$ almost everywhere. Conversely these
functions have all the displayed moments zero.
\end{lemma}
\begin{proof}
On the circle $(-\pi,\pi)$ define
\[
 h(x)=\begin{cases}
 \exp(i\pi/4-ix/2)F(x),&x>0,\\
 \exp(-i\pi/4-ix/2)F(-x),&x<0 .
 \end{cases}
\]
With Fourier coefficients defined using $\exp(-ikx)$, the integral
of $h(x)\exp(iqx)$ is twice the stated moment. Thus all negative
coefficients of $h$ vanish. The Taylor series of $B(z)=\sqrt{1-z^2}$,
with $B(0)=1$, has absolutely summable coefficients (the nonconstant
coefficients have size $O(k^{-3/2})$). Its boundary values are therefore
uniform limits of analytic polynomials. Multiplying $h$ by
$B(\e^{ix})$ preserves the absence of negative modes in $L^1$.
For $0<x<\pi$, $1-\e^{2ix}=2\sin x\,\exp(i x-i\pi/2)$, with the
root chosen continuously from inside the disk. At $x<0$ use conjugacy.
Hence $B(\e^{ix})h(x)=\sqrt{2\sin|x|}\,F(|x|)$ is real. Its positive
Fourier coefficients vanish by conjugacy as well, so it equals its
mean almost everywhere. This gives the asserted form. For the reverse
direction, $h$ for $F=1/\sqrt{\sin x}$ is proportional to the
boundary value of $(1-z^2)^{-1/2}$. The radial limits converge in
$L^1$: for $1/2<\rho<1$,
$|1-\rho^2\e^{2ix}|^2=(1-\rho^2)^2+4\rho^2\sin^2x$, giving the
integrable majorant $C|\sin x|^{-1/2}$ for the inverse square root.
The analytic radial approximants have no negative modes.
\end{proof}

Under $\ND$ the positivity of \eqref{eq:gapS} makes every moment in
\eqref{eq:moment} zero. Apply Lemma~\ref{lem:hardy} after the change
$x=\kappa s$. Positivity and interior smoothness of $r$ give
$r(s)=D\sin(\kappa s)$ everywhere inside. The smooth pole fixes
$r'(0)=1$ and therefore $D=1/\kappa$. This is the round metric of
radius $1/\kappa$. Conversely, if the metric is not round, at least one
fixed $q$ gives a nonzero limit. All sufficiently high members of this
sequence are open, with a uniform positive lower bound on the modulus
of their overlaps. Only the threshold in $n$ for this particular
metric and offset is asserted.

\section{Traveling packets on a torus}\label{sec:torus}
Set $\kappa=2\pi/L$. The operator $H_r=-\partial_s^2+Q_r$ is a bounded
real perturbation of the periodic free operator. In the following
argument $P_n$ is its spectral projection onto the cluster at
$\kappa^2n^2$, while $F_n$ projects onto the span of
$f_{\pm n}=L^{-1/2}\exp(\pm i\kappa ns)$. The clusters are taken only
for sufficiently large $n$. Min--max places precisely two eigenvalues
(counting multiplicity) within $\|Q_r\|_\infty$ of the free eigenvalue,
since neighboring free eigenvalues are separated by order $n$.

\begin{lemma}\label{lem:pair}
The normalized vector $w_n=P_n f_n/\|P_n f_n\|_2$ exists for all large
$n$, and $\|w_n-f_n\|_\infty=O(n^{-1})$.
\end{lemma}
\begin{proof}
For each unit eigenvector in the cluster its Fourier coefficients
outside $\{\pm n\}$ obey the same identity as in
Lemma~\ref{lem:pert}, with $E_j=\kappa^2j^2$. Summing over
$j\in\mathbb Z\setminus\{\pm n\}$ gives
$\sum|\lambda-E_j|^{-2}=O(n^{-2})$, by pairing signs and comparing
$|j^2-n^2|$ with $n\bigl||j|-n\bigr|$. Thus the off-pair component has
uniform and $L^2$ norms $O(n^{-1})$. The result applies uniformly
to unit vectors in $\ran P_n$ by expanding in its two orthonormal
eigenvectors. In the other direction expand $f_n$ in the actual
periodic eigenbasis. Since
$\|(H_r-\kappa^2n^2)f_n\|_2\le\|Q_r\|_\infty$ and all eigenvalues
outside the cluster differ from $\kappa^2n^2$ by at least $cn$,
$\|(1-P_n)f_n\|_2=O(n^{-1})$. Normalizing $P_nf_n$ changes it
by $O(n^{-2})$ in $L^2$. Its $F_n$-projection differs from $f_n$
by $O(n^{-1})$ in $L^2$, hence also uniformly by the explicit
two-character basis. The previous off-pair bound gives the conclusion.
\end{proof}

\begin{proposition}\label{prop:fourier}
For fixed integer $q\ge1$, every eigenvalue in the parent cluster
$P_{2n+q}$ lies above the two-child \emph{mass} threshold for every
choice of eigenvalues from $P_n$, for large $n$. More precisely the
smallest mass excess tends to $\kappa q$, and
\[
 \lim_{n\to\infty}\T(w_n,w_n;w_{2n+q})
 =\frac{\widehat A(q)}{\sqrt{2\pi L}},\qquad
 \widehat A(q)=L^{-1}\int_0^L A(s)\e^{-i\kappa qs}\dd s .
\]
\end{proposition}
\begin{proof}
Uniformly over either member of the $j$th cluster the mass is
$\kappa j+O(j^{-1})$. Subtract twice the largest child mass from the
smallest parent mass. In \eqref{eq:T} use Lemma~\ref{lem:pair} three
times; the bounded smooth $A$ yields $O(n^{-1})$ integral error. The
product $f_n^2\overline f_{2n+q}$ is exactly
$L^{-3/2}\exp(-i\kappa qs)$.
\end{proof}

If $\ND$ holds, the whole paired tensor vanishes eventually for each
$q$. The packet is a linear combination of actual eigenvectors, so its
overlap also vanishes. Since $A$ is real, its positive and negative
Fourier coefficients vanish together. Thus $A$ and $r$ are constant.
A Euclidean cylinder modulo the twisted end identification is a flat
torus. This completes the converse in Theorem~\ref{thm:main}.

If $r$ is nonconstant, choose $q$ with $\widehat A(q)\ne0$. Expand
the two unit packets in real orthonormal eigenbases of their clusters.
The sum of absolute values of the coefficients in each slot is at most
$\sqrt2$. Some individual eigenmode triple at each $n$ therefore has
overlap at least $|\T(w_n,w_n;w_{2n+q})|/(2\sqrt2)$ in modulus. Its
two children need not be identical. This distinction matters for a
split pair: the packet itself need not be a mode of definite mass.

\section{An independent angular test at a single well}\label{sec:angular}
High angular momentum probes a different part of the geometry. In the
orthogonal isothermal cylinder $g=w(x)(\dif x^2+\dif y^2)$, $y$ has
period $2\pi$. Take $x$ periodic on the untwisted torus or $x\in
\mathbb R$ with smooth closing poles on the sphere. Suppose $w$ has a
unique, nondegenerate global maximum $W=w(x_0)$. This hypothesis is
used only here. Twisted end gluing generally gives a
quasiperiodic radial boundary condition at nonzero angular momentum,
so the periodic ground-state argument here is not used on twisted tori.
Modes $u(x)\exp(iny)$ solve
\begin{equation}\label{eq:ang}
 -u''+n^2u=\lambda w u,\qquad
 a=W^{-1},\qquad \alpha=\sqrt{-w''(x_0)/(2W^3)}.
\end{equation}
Write $\lambda_j(n)$ for the eigenvalues in sector $n$, starting at
$j=0$. Its ground profile $u_n$ may be taken strictly positive.

\begin{lemma}[Two-level separation]\label{lem:well}
For $j=0,1$ and $n\to+\infty$,
$\lambda_j(n)=an^2+(2j+1)\alpha n+o(n)$.
\end{lemma}
\begin{proof}
Here are details of the harmonic approximation in the present weighted
problem. Laurent--L\'eautaud \cite[Lemma~3.6]{ll} obtain an eigenvalue
asymptotic at a local radius maximum; we need an ordering of the first
two levels at a unique global maximum. Put $h=1/n$. The form for
$h^2\lambda-a$ is
\[
 \frac{\int \bigl(h^2|u'|^2+(1-aw)|u|^2\bigr)\dd x}{\int w|u|^2\dd x}.
\]
Near $x_0$, writing $t=x-x_0$, $1-aw=bt^2+O(|t|^3)$ with
$b=-w''(x_0)/(2W)>0$. Use the first $j+1$ oscillator eigenfunctions,
dilated by $\sqrt h$ and cut off in a fixed small neighborhood. On
their span the rescaled numerator converges after division by $h$ to
the form of $-\partial_z^2+bz^2$, and the denominator to $W$ times
the ordinary squared norm. This gives the upper bounds
$(2j+1)h\sqrt b/W+o(h)$.

For the lower bounds choose a smooth quadratic partition of unity into
a near part, supported in $|t|<2\delta$, and a far part, supported in
$|t|>\delta$, with $\delta=h^{2/5}$. The localization error is at most
$C h^2\delta^{-2}\int w|u|^2=o(h)\int w|u|^2$, since its derivatives
are supported near $x_0$ where $w$ is bounded below. On the far part
$(1-aw)/w\ge c\delta^2\gg h$ by uniqueness, compactness away from
the well and, on the sphere, $w\to0$ at the ends. On the near part
$1-aw\ge (b-C\delta)t^2$, and $w\le W$. Extending the near component
by zero gives a function on the line. In any $(j+1)$-dimensional
trial space one can impose orthogonality of its near component to the
first $j$ line oscillator states for $b-C\delta$. On this nonzero
trial vector the near energy is at least
$(2j+1)h\sqrt{b-C\delta}/W$ times its weighted mass and the far
energy has at least this bound as well. Min--max proves the lower
bounds. Since $\sqrt b/W=\alpha$, undoing the scaling proves the
claim.
\end{proof}

For two copies of the ground mode at $n$, the forbidden-parent
eigenvalue threshold in sector $2n$ is
$T_n=4\lambda_0(n)+3\mu^2$. In units of $n$ above $4an^2$, the
positions of $\lambda_0(2n),T_n,\lambda_1(2n)$ tend to
$2\alpha,4\alpha,6\alpha$, respectively. Consequently, for every
sufficiently large $n$, under $\ND$ every
projection of $u_n^2$ on a radial excitation in sector $2n$ vanishes.
Here the full child is the complex mode $u_n(x)\exp(iny)$, whose
square has angular character $2n$; a real cosine squared would also
contain angular character zero. Completeness
in $L^2(w\dd x)$ gives the exact relation
\[
                    u_n^2=c_n u_{2n},\qquad c_n>0 .
\]
The Gaussian approximation proves only the gap; it does not prove
this product identity. Figure~\ref{fig:threshold} illustrates the
separation in a nonconstant torus metric, where silence does not hold.
\begin{figure}[!htb]
\centering\includegraphics[width=.93\linewidth]{02-angular-threshold.pdf}
\caption{Which parent levels are open in the single-well test?
On the untwisted $2\pi$-periodic torus with $w=\exp(0.1\cos x)$ and $\mu=0.1$, each symbol gives a computed
parent level relative to $T_n$, divided by $n$. Positive values are open.
Dashed lines mark the two limiting offsets. Connecting segments guide the
eye; these data demonstrate level separation, not an eigenfunction-square identity.}
\label{fig:threshold}
\end{figure}

For comparison with the rotational square mechanism of \cite{eng}, set
$F=\log u_n$, $\lambda=\lambda_0(n)$,
$\Lambda=\lambda_0(2n)$ and $D=(\Lambda-2\lambda)/2$. Dividing
\eqref{eq:ang} for $u_n$ and for $u_n^2$ by the respective profiles
and subtracting gives
\begin{equation}\label{eq:log}
 (F')^2=n^2-Dw,\qquad F''=(D-\lambda)w.
\end{equation}
On a periodic torus integration forces $D=\lambda$, giving $F$
constant and then $w$ constant. Thus no nonconstant metric in this
one-well family is silent. On a smooth sphere the regular angular-$n$
solution behaves as a nonzero constant times the $n$th power of
distance at each pole (the regular indicial root of \eqref{eq:ang}
in polar distance). Indeed the regular radial solution has the form $s^n(c+O(s^2))$
at the left pole, with $c\ne0$ and a smooth even factor; the other
indicial branch is singular. Since $\partial_x=r\partial_s$, $F'$
tends to $n$ there and to $-n$ at the right pole. Its zero in the interior gives $D>0$; its net
decrease gives $\lambda-D>0$. Applying \eqref{eq:log} to $p=F'$,
\[
 p'=-\frac{\lambda-D}{D}(n^2-p^2),\qquad
 p=-n\tanh(k(x-x_1)),\qquad k=\frac{n(\lambda-D)}D .
\]
It follows that $w=(n^2/D)\operatorname{sech}^2(k(x-x_1))$. The end
circumference divided by the distance to the pole tends to $2\pi k$,
so smoothness forces $k=1$. This is the round profile. With tied wells
several low parents may lie below $T_n$ and this exact-square argument
is unavailable; the meridional proof does not factor any such square.

\section{The infinitesimal test in a flat conformal class}\label{sec:conf}
Let $g_0$ be a flat metric on a two-torus and $g_t=\exp(2tf)g_0$ for
a real smooth $f$. This section allows $f$ to depend on both
coordinates. Use normalized Haar measure $\dif x$ of mass one and
characters $\chi_p$ indexed by dual-lattice momenta $p$; the flat
eigenvalue is $|p|^2$. In this normalization the triple product is
scaled by a fixed factor compared with unit modes in physical volume.
Write $f_q=\int f\overline{\chi_q}\dd x$. In two dimensions the
weighted eigenproblem and the inner product are exactly
\[
 \Delta_0 u=\lambda\exp(2tf)u,\qquad
 \langle u,v\rangle_t=\int\exp(2tf)u\overline v\dd x .
\]

\begin{proposition}\label{prop:deriv}
If $q\ne0$ and $f_q\ne0$, choose $m$ a positive integer with
$(4m+1)|q|^2>3\mu^2$. For child frequencies $i=j=mq$ and parent
$k=(2m+1)q$ the unperturbed mass inequality is strict. The first
derivative of the overlap, evaluated on any differentiable
continuations of the three characters in their respective spectral
clusters, is
\[
 -\frac{4m^2}{(2m+1)(4m+1)}f_q.
\]
In particular the open trilinear tensor is nonzero for all sufficiently
small nonzero $t$. Every nonconstant conformal direction is detected.
\end{proposition}
\begin{proof}
Conjugation by $\exp(tf)$ gives a self-adjoint elliptic family
$\exp(-tf)\Delta_0\exp(-tf)$ on fixed $L^2$. For each of the finitely
many distinct flat eigenvalues involved, its cluster projection is
differentiable, for instance by a resolvent integral around a circle
enclosing just that eigenvalue. Pull the cluster back to the weighted
space. A differentiable continuation $u_p$ of $\chi_p$ in the
resulting spectral subspace need not itself diagonalize the perturbed
operator. Write $D_t=\exp(-2tf)\Delta_0$ and $E_t$ for that weighted cluster.
Then $b_t=(D_t-|p|^2)u_p(t)$ belongs to $E_t$ and $b_0=0$.
Differentiating the identity $P_t b_t=b_t$ for the cluster projection
gives $\dot b_0\in E_0$. One can first use an analytic cluster frame
in the common operator domain, then express any differentiable
continuation in that frame. Since $\dot D_0\chi_p=-2|p|^2f\chi_p$,
testing $\dot b_0$ against an off-shell character gives
\[
 \langle \dot u_p,\chi_l\rangle_0
 =\frac{2|p|^2 f_{l-p}}{|l|^2-|p|^2},\qquad |l|^2\ne |p|^2 .
\]
Changing the first derivative inside the shell makes no difference
to the tensor derivative because the full three-shell tensor at zero
vanishes by strict openness on the flat metric.

Put $k=i+j+q$. The derivative of the volume form contributes $2f_q$.
From the two input modes one needs $l=k-j,k-i$, respectively. From
the conjugated output one needs $l=i+j$, using
$\overline{f_{-q}}=f_q$. The sum is
\begin{equation}\label{eq:pert}
 2 f_q\left[1+
 \frac{|i|^2}{|k-j|^2-|i|^2}
 +\frac{|j|^2}{|k-i|^2-|j|^2}
 +\frac{|k|^2}{|i+j|^2-|k|^2}\right].
\end{equation}
Strict openness rules out zero denominators here: equality of lengths
in any denominator would produce a momentum-conserving triple on the
three prescribed flat shells. For $i=j=v$, writing
$\alpha_0=|v|^2,\ \beta=|q|^2,\ \gamma=v\cdot q$, the expression
reduces to $-4\alpha_0\beta f_q/
[(\beta+2\gamma)(\beta+4\gamma)]$. With $v=mq$ this is the stated
coefficient. The strict mass inequality is equivalent to
$|k|^2-4|v|^2>3\mu^2$. All actual channels in the perturbed clusters
remain open for sufficiently small $|t|$, by continuity and finite
multiplicity. A nonzero value on chosen vectors entails a nonzero
entry in any complete eigenbasis of those clusters.
\end{proof}

\begin{corollary}\label{cor:path}
Suppose $g_t=\exp(2\sigma(t,x))g_0$, $\sigma(0,\cdot)=0$, depends
real analytically on $t$ with a convergent smooth-function-valued
Taylor series near $0$. If $\ND$ holds for every sufficiently small
$t$, then $\sigma(t,\cdot)$ is spatially constant near $0$.
\end{corollary}
\begin{proof}
Subtract the spatial average $c(t)$ from $\sigma$. If the fluctuation
first has nonzero coefficient $t^d f$, choose its nonzero harmonic
$q$ and the three fixed shells of Proposition~\ref{prop:deriv}. The
overlap for the reduced metric has leading term $t^d$ times the
displayed derivative, since its weight and cluster resolvents first
differ from the flat ones at order $d$. Restoring $\exp(2c(t))$
multiplies the normalized overlap by a nonzero scalar and rescales
all eigenvalues continuously from their original values. The
\emph{fixed} strict inequality for these shells persists, so the
leading term contradicts silence. All fluctuation coefficients vanish;
analytic convergence gives the conclusion.
\end{proof}

This is not a uniform neighborhood theorem. It assumes neither that
individual traveling waves diagonalize a split level nor that one
uniform radius of perturbation works for all Fourier harmonics. It
does not treat paths flat to all orders at the origin or general
variations of torus moduli.

\section{A finite window cannot certify silence}\label{sec:finite}
\begin{proposition}
Fix $\mu>0$ and a finite eigenvalue bound $\Lambda$. There is a smooth
nonflat metric on a two-torus for which every open triple with all
three eigenvalues at most $\Lambda$ has zero overlap, although
infinitely many open triples have nonzero overlap.
\end{proposition}
\begin{proof}
Take the square torus with coordinate periods $2\pi$ and metric
$\exp(2\epsilon\cos(Qx))(\dif x^2+\dif y^2)$ for an integer $Q$.
The symmetry group generated by $x\mapsto x+2\pi/Q$ and all
$y$-translations survives for every $\epsilon$. Its characters on
flat Fourier labels $(p,l)\in\mathbb Z^2$ record $(p\bmod Q,l)$.
Choose a spectral boundary $\Lambda'>\Lambda$ in a flat gap, then
$R$ so that all flat labels of eigenvalue $<\Lambda'$ have
$|p|,|l|\le R$. Choose $Q>3R$. The symmetry characters in this
finite set are pairwise distinct.

For small $|\epsilon|$, the projection below $\Lambda'$ is continuous
and has the same finite multiplicity in each character as at zero.
For instance, its operator norm distance from the flat projection
after unitary conjugation tends to zero; it commutes with the same
character projections because the conjugating weight is invariant.
This also rules out new characters. Each character present in the
window therefore labels a unique mode, even if coincident eigenvalues
in different characters have to be diagonalized simultaneously with
the symmetry. A nonzero overlap requires $p_c\equiv p_a+p_b\bmod Q$
and $l_c=l_a+l_b$. Since $|p_a+p_b-p_c|\le3R<Q$, the first
congruence is ordinary equality. All these finitely many triples
obey the \emph{strict} inequality $m_c<m_a+m_b$ at the flat metric,
using $\mu>0$. Choose a sufficiently small nonzero $\epsilon$ so that
all retain this inequality. Thus every open entry in the simultaneous symmetry basis vanishes.
Multilinearity on each triple of eigenspaces gives the same conclusion
for arbitrary eigenfunctions in the window, including mixtures of
characters at coincident eigenvalues. The curvature
$-\exp(-2\epsilon\cos(Qx))\partial_x^2(\epsilon\cos(Qx))$ is not
identically zero. The metric is circle-invariant, so
Proposition~\ref{prop:fourier} and its converse argument give
infinitely many higher open witnesses.
\end{proof}

\section{Scalar interpretation and quantitative examples}\label{sec:num}
For a real scalar field on a fixed product $\mathbb R^{1,3}\times M$,
a uniform potential
\[
 U(z)=\frac{\mu^2z^2}2+\frac{g_3z^3}6+\frac{g_4z^4}{24},\qquad
 g_3\ne0,\qquad g_4\ge\frac{g_3^2}{3\mu^2},
\]
has a global minimum at zero: divide by $z^2$ and complete the square
to obtain $g_4(z+2g_3/g_4)^2/24+\mu^2/2-g_3^2/(6g_4)$.
Expansion in a real orthonormal eigenbasis gives the masses above and
tree cubic vertex $g_3 C(a,b;c)$. A parent at rest has positive
two-body phase space precisely above threshold. With identical children
the conventional four-dimensional partial width is
\[
 \Gamma_{c\to aa}
 =\frac{|g_3C(a,a;c)|^2}{32\pi m_c}
       \sqrt{1-4m_a^2/m_c^2}.
\]
For distinct children replace the prefactor $1/(32\pi)$ by $1/(16\pi)$
and use the phase-space factor
$\big[(1-(m_a+m_b)^2/m_c^2)(1-(m_a-m_b)^2/m_c^2)\big]^{1/2}$.
Along the meridional sequences constructed above $m_c\asymp n$ and
$m_c-m_a-m_b$ tends to a positive constant. The child mass difference
is zero on the sphere and $O(n^{-1})$ within a torus pair. Thus this
factor is of order $n^{-1/2}$ and the selected unit-mode witnesses
give partial widths bounded below by a metric- and coupling-dependent
positive constant times $n^{-3/2}$ in this tree model. No bound is
uniform over deformations or an effective theory's ultraviolet cutoff.
A free field, a spatially varying coupling, engineered derivative
vertices or different species do not implement this test. A closed
cavity alone has no continuum of longitudinal momenta. Neither the
selection rule nor the tree induction of Section~\ref{sec:forward}
controls loops or mass renormalization.

\paragraph{Meridional examples.}
Take $L=\pi$ on the sphere, with
$r=\sin s\,[1+0.3\sin^2s(1+0.4\cos s)]$. For $t=\cos s$ set
$h=r/\sin s$. The Legendre Galerkin matrix is diagonal with entries
$j(j+1)$ before adding multiplication by the bounded potential
\[
 V(t)=\frac{(1-t^2)h''(t)-2t h'(t)}{2h(t)}
       -\frac{(1-t^2)h'(t)^2}{4h(t)^2}.
\]
This follows by substituting $r=r_0h$ into $Q_r-Q_{r_0}$. In the
normalized Legendre basis use Gauss--Legendre quadrature for its matrix
and for the triple products with weight $h^{-1/2}$. On the periodic
torus take $L=2\pi$ and $r=\exp(0.4\cos s+0.15\cos 2s)$. Form
$-\partial_s^2+Q_r$ in a Fourier basis and project the positive
character onto the relevant pair. Table~\ref{tab:wit} gives real
overlaps in full surface normalization at $\mu=0.7$. Limits are
computed from the separate density integrals; inputs are not fitted
to the output. Figure~\ref{fig:limits} compares all the sampled offsets,
not just the two shown in the table.

\begin{table}[!htb]
\centering\small
\begin{tabular}{rrr@{\hspace{1.7em}}rrr}
\toprule
\multicolumn{3}{c}{Sphere, $q=2$}&\multicolumn{3}{c}{Torus, $q=1$}\\
\cmidrule(lr){1-3}\cmidrule(lr){4-6}
$n$&Overlap&Mass excess&$n$&Packet overlap&Least excess\\
\midrule
10&0.00575186&1.47149 &10&$-0.01450416$&0.96033\\
20&0.00635188&1.48558 &20&$-0.01494820$&0.98030\\
40&0.00668982&1.49275 &40&$-0.01517926$&0.99019\\
80&0.00686965&1.49636 &60&$-0.01525764$&0.99347\\
$\infty$&0.00705734&1.50000 &$\infty$&$-0.01541648$&1.00000\\
\bottomrule
\end{tabular}
\caption{Invariant modes from the two baseline profiles. The minimum
excess on the right is over the whole pair of parent and child
clusters, not an assigned mass for a packet.}\label{tab:wit}
\end{table}

The baseline sphere uses degrees through 230 and 1000 quadrature
nodes; the torus uses Fourier labels through $\pm180$ and 2048 grid
points. At $n=40$ varying the spherical cutoff from 100 to 200 with
500 to 900 nodes changes the $q=2$ entry by less than $10^{-10}$.
Periodic cutoffs 100, 140, 180 at 1024, 2048, 4096 points agree on
the $q=1$ entry within $10^{-13}$.
The round overlap control is
below $7\times10^{-12}$, the flat overlap control below $10^{-15}$.
Their exact zeros follow from Section~\ref{sec:forward}, not from
finite precision. Baseline matrix eigen-residuals are below
$2\times10^{-10}$ in these runs. None of these is a certified
continuum error estimate.

\begin{figure}[!htb]
\centering\includegraphics[width=.93\linewidth]{03-density-limits.pdf}
\caption{Approach to the limiting density integrals for the two baseline
profiles. Points give the absolute difference between the real parts of the computed
overlap and its predicted limit, on a logarithmic vertical
scale; segments join sampled indices without fitting a rate. The torus
overlap is evaluated on projected packets, not single eigenvectors.
Offset $q=4$ was sampled on the sphere only.}\label{fig:limits}
\end{figure}

Spherical controls $r=\sin s[1+a\cos^2s\sin^2s]$ have two maxima for
$a=3$ and a quartic equatorial maximum for $a=1/2$. At $n=20,q=2$
their couplings are $0.00416181$ and $0.00097305$. The periodic radii
$2+0.2\cos 2s+0.1\sin^2s\cos s$ (equal maxima of unequal
curvatures) and $2-0.2(1-\cos s)^2$ (quartic maximum) give real
packet overlaps $-0.00033790$ and $-0.00744216$ at $n=20,q=1$.
All four tests are above threshold. They illustrate why the
one-well hypothesis of Section~\ref{sec:angular} is not needed for
the meridional test.

\paragraph{Independent angular and conformal controls.}
In coordinate-average rather than full-area normalization, the
even-in-$x$ parent of $x$-frequency $Q$ and $y$-frequency $2n$ on
the flat square torus couples, under $f=\cos Qx$, to two children
of zero $x$-frequency and $y$-frequency $n$. Equation~\eqref{eq:pert}
applied to both signs of $Q$ gives slope $-2\sqrt2\,n^2/Q^2$ for the
unit cosine parent. For $Q=n=1$, $\mu=0.1$, the weighted Fourier
eigenproblem gives $C(0.001)/0.001=-2.82817338$ against
$-2\sqrt2=-2.82842712$. At $t=0.05$ cutoffs 8 through 40 give
$C=-0.11580873$. In the well $w=\exp(0.1\cos x)$, including both
odd and even parents, $(\lambda_1(2n)-T_n)/n$ is $0.40521665$,
$0.40483125$ and $0.40474744$ for $n=10,50,100$, against
$2\alpha=0.40465560$. At $n=100$ the largest open coupling is
$0.00146685$ at cutoffs 50 and 70.

Finally, use $t=\tanh x$ on the rotational sphere and deform the
round metric by $\exp(2\epsilon P_2(t))$. An associated-Legendre
Galerkin pencil in sectors $n,2n$ gives, for $n=5$, $\epsilon=0.05$,
$\mu=0.1$, a largest open coupling of $0.00129403$ and squared
product norm outside the parent ground state $1.67465\times10^{-6}$
in round-average normalization. Truncations 12, 24, 36 agree to the
digits displayed. As a coordinate-change control use the multiplier
$(\cosh a-t\sinh a)^{-2}$ for $a=0.2$. This merely translates the
isothermal coordinate in the round conformal factor. The largest
open coupling is below $4\times10^{-15}$ for $n=1,5$. The experiment
distinguishes a geometric perturbation from this pullback.

\section{Boundary of the conclusion}
The vanishing moments characterize two symmetry classes. They say
nothing yet about the existence of a Killing field on an arbitrary
silent surface. A regularity conclusion is known. In a real eigenbasis, a nonzero
triple satisfies $|m(\lambda_k)-m(\lambda_l)|\le m(\lambda_j)$ by
symmetry. Since $0\le m(\lambda)-\sqrt{\lambda}\le\mu$, the
differences $|\sqrt{\lambda_k}-\sqrt{\lambda_l}|$ on that support
are bounded by $m(\lambda_j)+\mu$ for fixed $j$. The coefficients
there are bounded by $\|\phi_j\|_\infty$. These bounds imply the
fixed-$j$ exponential off-diagonal estimate of Greilhuber--Speciel
\cite[Thm.~A]{gs}, hence real analyticity in a compatible atlas.
Analyticity gives neither the circle action needed above nor an
\emph{entire} adapted complexification. Their Open Problem~2 concerns
constant nonnegative curvature on surfaces under the weaker
finite-product-algebra hypothesis.
Product bandlimits for a homogeneous Casimir \cite[Thm.~8.1]{ffp} or
under all-order derivative assumptions \cite[Thm.~A.1]{fm} are not
converses for the sharp massive threshold. Polynomial diffusion
operators \cite{boz} come with a measure and degree filtration which
are not given here. Conical poles change the polar endpoint problem.

Even in other dimensions an arbitrary homogeneous metric need not
obey the sharp law. For example, on a Berger-type $SU(2)$ metric
the eigenvalues of spin $j$, body weight $m$, have the form
$a j(j+1)+(c-a)m^2$ with $a,c>0$. Take two spin-$j$ modes of body
weights $j$ and $-j$ and project their product onto spin $2j$,
weight zero. This Clebsch--Gordan coefficient is nonzero: the
maximal-spin projection is symmetrization and the product of the two
extreme monomials has nonzero symmetrization. The other matrix index
may be chosen highest in both factors to have a nonzero projection as
well. The leading child masses are $\sqrt c\,j$ and the parent mass
is $2\sqrt a\,j$, so $c<a$ gives open triples for large $j$.
This higher-dimensional control is not a counterexample to the surface
theorem. A converse without any circle action on a smooth surface,
and quantitative detection with prescribed geometric separation and
regularity, remain open here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at the EQP.ai research laboratory, selected the problems,
developed the research and validation methods, and oversaw the work.
Generative AI assisted with the derivations, literature analysis,
computations, and manuscript preparation. GPT-6.1 Sol at extra-high effort assisted with the original study and
its extension. GPT-6.2 Astra Ultra assisted with this manuscript.
The results are presented with written proofs. No human proof
verification or formalization is claimed.

\end{document}